\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]\newtheorem{thmA}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\Qb}{\overline{\mathbb Q}}\newcommand{\LL}{\mathbb L}\newcommand{\D}{\Delta}\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Xt}{\widetilde X}\newcommand{\Yt}{\widetilde Y}
\title{Concordance of fibered knots with the same zero-surgery}
\author{Maksym Yaromych}
\address{Yaromych Discovery Lab}
\urladdr{https://orcid.org/0009-0005-3299-6695}
\date{30 December 2026}
\begin{document}
\begin{abstract}
If two different fibered knots with irreducible Alexander polynomial are concordant, the slice--ribbon conjecture is false. Pairs with the same $0$-surgery are natural candidates, since many concordance invariants cannot tell them apart. We study such pairs. First, we attach to a knot $K$ the nilpotent (Malcev) type of its infinite cyclic cover with the action of the meridian and the class of the longitude. Under an arithmetic condition on the Alexander polynomial $\D_K$ it is preserved by every concordance whose exterior has no extra homology at the roots of $\D_K$. For $13n2527$ and its reverse, and for $10_{132}$ and a companion $S$ with the same $0$-surgery, the invariant differs. So a common upper bound $J$ of such a pair for ribbon concordance satisfies $\D_K^3\mid\D_J$ and is not fibered. Second, with $d$-invariants of double branched covers and Khovanov-type invariants we show that five small knots are not concordant to certain companions with the same $0$-surgery, and we list three pairs that all these invariants leave open. Third, assuming the main theorem of a recent preprint of Brejevs, we show that four non-invertible knots are not concordant to their reverses. The second and third part and the comparison of invariants in the first part are computer-assisted. No pair is shown to be concordant, and the slice--ribbon conjecture is not decided.
\end{abstract}
\maketitle

\section{Introduction}
Two knots in $S^3$ are \emph{concordant} if they cobound an annulus in $S^3\times I$; a knot is slice if it is concordant to the unknot, and the slice--ribbon conjecture of Fox says that every slice knot is ribbon. Let $K_1\ne K_2$ be fibered knots with irreducible Alexander polynomial. Miyazaki proved that $K_1\#-K_2$ is not homotopy-ribbon, and so not ribbon \cite[Theorem 5.5]{Mi}. If $K_1$ and $K_2$ were concordant, $K_1\#-K_2$ would be slice, and the slice--ribbon conjecture would be false.

Where should one look for such pairs? Akbulut and Kirby conjectured that knots with the same $0$-surgery are concordant \cite[Problem 1.19]{Ki}. Livingston's knots that are not concordant to their reverses \cite{Li} are counterexamples if orientations are ignored. Abe and Tagami \cite{AT} observed that by Miyazaki's theorem the slice--ribbon conjecture contradicts the conjecture of Akbulut and Kirby also for suitable orientations, and they proposed a pair of fibered knots with the same $0$-surgery, one of them $6_3$, as a potential counterexample to the slice--ribbon conjecture. Yasui \cite{Ya} disproved the oriented version of the conjecture of Akbulut and Kirby, Miller and Piccirillo \cite{MP} found non-concordant knots with the same $0$-trace, and Cochran, Franklin, Hedden and Horn \cite{CFHH} treated homology cobordant $0$-surgeries. So knots with the same $0$-surgery need not be concordant, but for a given pair the question can be hard. Obstructions of Casson--Gordon type to the sliceness of $K_1\#-K_2$ depend only on the two $0$-surgeries, and if these agree, the diagonal metabolizer passes all of them. The same holds for a non-invertible knot $K$ and its reverse $K^r$ if the $0$-surgery has a symmetry that reverses the class of the meridian; $13n2527$ is an example.

We call a knot $K'$ a \emph{companion} of $K$ if it is different from $K$ and has the same $0$-surgery. By Gabai's theorem companions of fibered knots are fibered.

\begin{thmA}[Theorem \ref{thm:main}, Corollary \ref{cor:ribbon}]\label{A}
Let $\D$ be a symmetric irreducible polynomial which is a simple factor of $\D_{K_1}$ and of $\D_{K_2}$ and satisfies the arithmetic condition of Theorem~\ref{thm:main}, and let $M_n$ be the invariant defined below with the roots of $\D$. It is preserved by concordances whose exterior has the property that $\D$ does not divide the order of the relative Alexander modules. If $M_n(K_1)\ne M_n(K_2)$, a common upper bound $J$ of $K_1$ and $K_2$ for ribbon concordance satisfies $\D^3\mid\D_J$.
\end{thmA}
\begin{thmA}[Theorem \ref{thm:fib}]\label{B}
Let $K_1,K_2$ be fibered, $K_1$ hyperbolic, with Alexander polynomials without factors of the form $f(t)f(t^{-1})$. If they cobound a concordance in a homology $S^3\times I$ whose exterior fibers compatibly, then $K_1=K_2$ as oriented knots.
\end{thmA}
\begin{thmA}[computer-assisted, Sections \ref{sec:comp}--\ref{sec:rev}]\label{C}
The following statements hold.
\begin{enumerate}
\item $M_7(13n2527)\ne M_7(13n2527^r)$ and $M_3(10_{132})\ne M_3(S)$, where $S$ is a knot of volume $7.5646\ldots$ with the same $0$-surgery as $10_{132}$.
\item $8_{21}$, $9_{42}$, $10_{125}$, $10_{136}$ and $10_{159}$ are not smoothly concordant to the companions listed in Table~\ref{tab:pairs}, which have the same $0$-surgery.
\item $13n1279$, $14n2037$, $14n14813$ and $14n15447$ are not concordant to their reverses, even topologically, if the main theorem of the preprint \cite{Br} is correct.
\end{enumerate}
\end{thmA}
The pairs $(10_{132},S)$, $(7_7,7_7')$, $(8_{12},8_{12}')$ of Table~\ref{tab:pairs} and $(13n2527,13n2527^r)$ remain open.

\subsection*{Outline} Sections 2 to 4 contain the invariant and Theorems \ref{A} and \ref{B}. Section \ref{sec:comp} describes the computation of the invariant. Section \ref{sec:pairs} treats pairs with the same $0$-surgery, Section \ref{sec:rev} knots and their reverses. Section \ref{sec:lean} says what was verified in Lean and what was not.

\section{The invariant}
Let $K$ be an oriented knot in an integral homology sphere, $X$ its exterior, $\mu,\ell\in\pi=\pi_1(X)$ a meridian and longitude based on $\partial X$, $\tau\colon\pi\to\Z$ the map with $\tau(\mu)=1$. Put $k=\Qb$. For $\rho\in k^*$ let $k_\rho$ be $k$ with $\pi$ acting by $\rho^{\tau}$.

Fix an irreducible factor $\D$ of $\D_K$ over $\Q$, let $\Lambda_0$ be its set of roots, and assume that these are \emph{simple} roots of $\D_K$. Then $H^1(X;k_\lambda)=k\cdot a_\lambda$ for $\lambda\in\Lambda_0$. Let $A$ be the $k$-vector space with basis $e_\lambda$, let $S(e_\lambda)=\lambda e_\lambda$, and let $\LL=\bigoplus_{m\ge1}\LL_m$ be the free Lie algebra on $A$ with the induced action of $S$; $\LL_{\le n}=\LL/\bigoplus_{m>n}\LL_m$. For a derivation $D$ of $\LL_{\le n}$ of positive degree commuting with $S$ put
\[ G_n(D)=\exp(\LL_{\le n})\rtimes\langle t\rangle,\qquad t\text{ acting by }S\exp(D). \]

\begin{definition}\label{def:adm}
$K$ is \emph{admissible to level $n$} if every eigenvalue $\rho$ of $S$ on $\LL_m$, $2\le m\le n$, is either $1$, or lies in $\Lambda_0$, or is not a root of $\D_K$.
\end{definition}

\begin{lemma}\label{lem:model}
If $K$ is admissible to level $n$, there are $D$ and a homomorphism $\rho_K\colon\pi\to G_n(D)$ with $\rho_K(\mu)=t$ whose degree one part is $\sum_\lambda a_\lambda e_\lambda$, with all $a_\lambda(\mu)=0$. The pair $(D,\rho_K)$ is unique up to rescaling the $e_\lambda$ and up to automorphisms $\exp(h)$, $h$ a derivation of positive degree commuting with $S$.
\end{lemma}
\begin{proof}
First, $H^*(X,\mu;k_1)=0$, since $\mu\to X$ is a homology equivalence. If $\rho\neq1$ then $H^*(\mu;k_\rho)=0$, so $H^*(X,\mu;k_\rho)=H^*(X;k_\rho)$; this vanishes when $\rho$ is not a root of $\D_K$. For $\lambda\in\Lambda_0$ a simple root, $H^0=H^3=0$, $H^1=k\,a_\lambda$, and $H^2$ is one-dimensional, spanned by $a_\lambda\cup\tau$: the cup product with $\tau$ is the Bockstein of the extension of $k_\lambda$ by itself given by a Jordan block, and it is injective on $H^1$ exactly when the $\lambda$-part of $H_1(\Xt;k)$ is semisimple.

Argue by induction on $m$. The kernel of $G_m\to G_{m-1}$ is the $\pi$-module $\LL_m$, a sum of $k_\rho$'s. The obstruction to lifting $\rho_{m-1}$ relative to $\mu$ lies in $H^2(X,\mu;\LL_m)$, and it can be non-zero only in the summands with $\rho\in\Lambda_0$. Changing the component $D\colon A\to\LL_m$ by $c$ changes the obstruction by $\sum_\lambda (a_\lambda\cup\tau)\otimes c(e_\lambda)$. So there is exactly one choice of this component for which the obstruction vanishes. Two lifts differ by an element of $H^1(X,\mu;\LL_m)=\bigoplus_\lambda k\,a_\lambda\otimes(\LL_m)_\lambda$, that is, by $\exp(h)$ with $h\in\Hom_S(A,\LL_m)$.
\end{proof}

Let $M_n(K)$ be the equivalence class of the pair $\bigl(D,\log\rho_K(\ell)\bigr)$ under the changes in Lemma~\ref{lem:model}. If $K$ is fibered, $\D=\D_K$ and $F$ is the fiber group, then $M_n(K)$ is the $n$-step Malcev completion of $F$ with the monodromy and the boundary class.

\section{Behavior under concordance}
Let $K_1,K_2$ cobound a locally flat annulus $C$ in a homology $S^3\times I$, with exterior $Y\supset X_1,X_2$. Choosing the base arc on the boundary of a tube around $C$ we get $\mu_1=\mu_2$ and $\ell_1=\ell_2$ in $\pi_1(Y)$.

For an algebraic number $\rho$ let $m_\rho\in\Z[t]$ be its primitive minimal polynomial.
\begin{lemma}\label{lem:unit}
If $\rho\ne0$ and $m_\rho(1)\neq\pm1$ then $H_*(Y,X_i;k_\rho)=0$.
\end{lemma}
\begin{proof}
$H_*(Y,X_i;\Z)=0$, so the finite free complex $C_*(\Yt,\Xt_i)$ over $\Z[t^{\pm1}]$ becomes contractible at $t=1$. Lifting a contraction, one finds $\theta\in\Z[t^{\pm1}]$ with $\theta(1)=1$ which annihilates $H_*(\Yt,\Xt_i)$. If $H_*(Y,X_i;k_\rho)\ne0$ then $\theta(\rho)=0$, so $m_\rho$ divides $\theta$ in $\Z[t^{\pm1}]$ by Gauss, and $m_\rho(1)=\pm1$.
\end{proof}

\begin{theorem}\label{thm:main}
Let $K_1,K_2$ be as above, both having $\D$ as a simple factor of the Alexander polynomial, with simple roots. Assume that every eigenvalue $\rho\notin\{1\}\cup\Lambda_0$ of $S$ on $\LL_m$, $2\le m\le n$, satisfies $m_\rho(1)\ne\pm1$. If $\D$ does not divide the order of $H_*(\Yt,\Xt_i;\Q)$ for $i=1,2$, then $M_n(K_1)=M_n(K_2)$.
\end{theorem}
\begin{proof}
Since $\D_{K_i}(1)=\pm1$, roots $\rho$ of $\D_{K_i}$ have $m_\rho(1)=\pm1$, so both knots are admissible to level $n$. By Lemma~\ref{lem:unit} and the hypothesis on $\D$, the restrictions $H^*(Y,\mu;k_\rho)\to H^*(X_i,\mu;k_\rho)$ are isomorphisms for every $\rho$ occurring in $\LL_{\le n}$ (for $\rho=1$ because $H_*(Y,X_i;\Z)=0$). Hence the proof of Lemma~\ref{lem:model} applies to $Y$ and gives $\rho_Y\colon\pi_1(Y)\to G_n(D)$, and $\rho_Y|_{\pi_1(X_i)}$ is a model for $K_i$. As $\ell_1=\ell_2$ in $\pi_1(Y)$, both have the same $D$ and the same $\log\rho(\ell)$.
\end{proof}

\begin{corollary}\label{cor:ribbon}
Let $\D$ be symmetric and irreducible, a simple factor of $\D_{K_1}$ and of $\D_{K_2}$, satisfying the arithmetic condition of Theorem~\ref{thm:main}, and suppose that the invariants $M_n$ formed with the roots of $\D$ differ. If $K_1\le J$ and $K_2\le J$ (ribbon, or strongly homotopy-ribbon), then $\D^3\mid\D_J$. In particular $2g(J)\ge3\deg\D$.
\end{corollary}
\begin{proof}
Let $W_i$ be the exterior of the concordance from $K_i$ to $J$. It is obtained from $X_i\times I$ by adding equally many $1$- and $2$-handles, so $H_*(\widetilde W_i,\Xt_i;\Q)$ is concentrated in degree one; let $p_i$ be its order. Then $H_2(\widetilde W_i;\Q)=0$ and $H_1(\widetilde W_i;\Q)$ has order $\D_{K_i}p_i$. By duality $H_*(\widetilde W_i,\Xt_J;\Q)$ is concentrated in degree two and has order $p_i(t^{-1})$. Hence $\D_J\doteq\D_{K_i}p_i(t)p_i(t^{-1})$ \cite{Gi,FP}. For $Y=W_1\cup_{X_J}W_2$ the orders in Theorem~\ref{thm:main} divide powers of $\prod_i p_i(t)p_i(t^{-1})$. So $\D\mid p_i(t)p_i(t^{-1})$ for some $i$, and as $\D$ is irreducible and symmetric, $\D\mid p_i$ and $\D^2\mid p_i(t)p_i(t^{-1})$.
\end{proof}
\begin{remark}
Nothing is claimed when all the invariants $M_n(K_1)$ and $M_n(K_2)$ agree.
\end{remark}

\section{Fibered concordances}
In this section we use the following fact about homeomorphisms of reducible $3$-manifolds; compare \cite[Appendix A]{Bo}.
\begin{lemma}\label{lem:irr}
Let $M$ be a compact connected orientable $3$-manifold whose boundary is connected and not a sphere, $M_0$ its prime summand containing $\partial M$, and $\Phi\colon M\to M$ a homeomorphism fixing a base point on $\partial M$. Then $\Phi_*$ maps the free factor $\pi_1(M_0)\subset\pi_1(M)$ to itself, and $\Phi|_{\partial M}$ extends to a homeomorphism $\Phi_0$ of $M_0$ inducing this automorphism.
\end{lemma}
\begin{proof}
Consider compact connected $P\subset M$ containing $\partial M$ whose other boundary components are spheres, and let $\widehat P$ be $P$ with these capped by balls. Let $P_1$ be $M_0$ minus a ball, $P_2=\Phi(P_1)$ and $\Sigma=\Phi(\partial P_1\smallsetminus\partial M)$. Then $\widehat P_1\cong\widehat P_2\cong M_0$ is irreducible. Starting with $P=P_1$ we change $P$, keeping the subgroup $\pi_1(P)$ and the manifold $\widehat P$ rel $\partial M$, until $\Sigma\cap\partial P=\emptyset$. Take an innermost disc $E\subset\Sigma$ with $\partial E$ on a sphere $R\subset\partial P$. If $E$ lies outside $P$, replace $P$ by $P\cup\nu(E)$. If $E\subset P$, then $E$ together with one of the two discs of $R$ bounds in $\widehat P$ a ball away from $\partial M$ and from the ball capping $R$; replace $P$ by the component of $P\smallsetminus\nu(E)$ that contains $\partial M$, which removes a punctured ball. Both changes have the stated properties and reduce $\Sigma\cap\partial P$. At the end let $P'$ be the component of $P\cap P_2$ containing $\partial M$. Both $P$ and $P_2$ are obtained from $P'$ by attaching pieces along spheres, which bound balls in $\widehat P$, respectively $\widehat P_2$, on the side away from $\partial M$. So the pieces are punctured balls, $\pi_1(P)=\pi_1(P')=\pi_1(P_2)$, and $\widehat P\cong\widehat{P'}\cong\widehat P_2$ rel $\partial M$. Compose $\Phi\colon\widehat P_1\to\widehat P_2$ with this identification.
\end{proof}

\begin{theorem}\label{thm:fib}
Let $K_1,K_2$ be fibered knots in $S^3$, $K_1$ hyperbolic, with $\D_{K_1},\D_{K_2}$ having no factor of the form $f(t)f(t^{-1})$, $f$ a non-unit. If they cobound a concordance in a homology $S^3\times I$ whose exterior $Y$ fibers over $S^1$ with compact fiber $M$, extending the fibrations of $X_1,X_2$, then $K_1=K_2$ as oriented knots.
\end{theorem}
\begin{proof}
\emph{Step 0: reduction to an irreducible fiber.} $M$ is connected, since $\pi_1(Y)\to\Z$ is onto, and $\partial M=F_1\cup A\cup F_2$ is connected, where $A$ is an annulus. Let $\Phi$ be the monodromy of $Y$, isotoped to fix a point of $A$. As $H_*(Y;\Q)\cong H_*(S^1;\Q)$, the map $\Phi_*-1$ is invertible on $H_1(M;\Q)$. Let $M_0,\Phi_0$ be as in Lemma~\ref{lem:irr}. Then $H_1(M_0;\Q)$ is a $\Phi_*$-invariant summand of $H_1(M;\Q)$, so $\Phi_{0*}-1$ is injective, hence invertible, on it. Let $Y_0$ be the mapping torus of $\Phi_0$. It has the same boundary as $Y$, this boundary is connected, and $H^1(Y_0;\Q)=\Q$ restricts injectively to $\partial Y_0$. Therefore
\[ H_3(Y_0;\Q)\cong H^1(Y_0,\partial Y_0;\Q)=0. \tag{1}\]
From now on we work in $M_0$, which is irreducible with non-empty boundary.

\emph{Step 1: $F_1$ and $F_2$ are incompressible in $M_0$.} Let $C\subset M_0$ be a maximal compression body with exterior boundary $F_1$. Its interior boundary is incompressible on both sides, so $\pi_1(C)\to\pi_1(M_0)$ is injective, and a simple closed curve of $F_1$ bounds a disc in $C$ if and only if it is null-homotopic in $M_0$. Hence $\Phi_0$ maps a system of compressing discs of $C$ to discs with the same boundaries as discs of $C$. As $M_0$ is irreducible, such discs are isotopic rel boundary, and we may assume $\Phi_0(C)=C$ (compare \cite[Theorem 2.1]{Bo}). The kernel of $H_1(F_1;\Q)\to H_1(C;\Q)$ is spanned by boundaries of disjoint discs, so it is isotropic, and it is invariant; if it were non-zero, $\D_{K_1}$ would have a factor $f(t)f(t^{-1})$. So it is zero, all compressing discs have separating boundary, and $H_1(F_1;\Q)$ is the orthogonal sum of the first homologies of the components of the interior boundary $\partial_iC$. Suppose $\partial_iC$ has a closed component $S'$; it has positive genus. The mapping torus $T\subset Y_0$ of its $\Phi_0$-orbit is a closed connected two-sided $3$-manifold, and by (1) it separates $Y_0$. Let $Y_b$ be the side not containing $\partial Y_0$. Then $M_0\cap Y_b$ is a compact $3$-manifold with boundary the orbit of $S'$, the kernel of $H_1(\partial(M_0\cap Y_b);\Q)\to H_1(M_0\cap Y_b;\Q)$ is an invariant Lagrangian, and again $\D_{K_1}$ has a factor $f(t)f(t^{-1})$, a contradiction. So $\partial_iC$ is connected, of genus $g(F_1)$, and $C$ is a product. The same applies to $F_2$. By symmetry of $\D_{K_i}$ the hypothesis says that $\D_{K_i}$ is a product of distinct symmetric irreducible polynomials; since $\D_{K_1}\D_{K_2}$ is of the form $f(t)f(t^{-1})$ (Fox--Milnor), $\D_{K_1}=\D_{K_2}$ and $g(F_1)=g(F_2)$.

\emph{Step 2.} Let $\Sigma$ be the characteristic submanifold of the Haken pair $(M_0,F_1\sqcup F_2)$ \cite{JS,Jo}; $\Phi_0$ preserves it up to isotopy. Since $K_1$ is hyperbolic, its monodromy $\varphi_1$ is pseudo-Anosov, so $\Sigma\cap F_1$ is, up to isotopy, either contained in a collar of $\partial F_1$ or all of $F_1$. In the first case $F_1$ lies, up to a collar, in a component of $M_0\smallsetminus\Sigma$, which is simple relative to $F_1\sqcup F_2$ and its frontier annuli and tori; the mapping class group of such a piece is finite (Johannson; it also follows from hyperbolization with geodesic boundary and Mostow rigidity). Then a power of $\varphi_1$ is isotopic to the identity, a contradiction. In the second case the component $P$ of $\Sigma$ containing $F_1$ is an $I$-bundle, because $\chi(F_1)<0$. If it were twisted, $F_1$ would be its whole horizontal boundary and a connected double cover of the base; as $\partial F_1$ is connected, it would double cover the boundary circle of the base, and the vertical boundary of $P$ would contain a M\"obius band, impossible in the boundary of an orientable manifold. So $P\cong F_1\times I$. Its other end is disjoint from $F_1$, hence lies in $F_2$; it is an invariant essential subsurface with one boundary circle and genus $g(F_2)$, so it is isotopic to $F_2$. The product structure matches the orientations of the fibers. Thus $\varphi_1$ and $\varphi_2$ are conjugate up to isotopy and boundary twists, and $X_1\cong X_2$ by a homeomorphism preserving the orientation, the longitude and the direction of the flow. It carries $\mu_1$ to $\mu_2\ell_2^{\,j}$, and $j=0$ because non-trivial surgery on a non-trivial knot never gives $S^3$ \cite{GL}. So $K_1=K_2$ as oriented knots.
\end{proof}

\begin{corollary}
If distinct $K_1,K_2$ as in Theorem~\ref{thm:fib} satisfy $K_1\le J\ge K_2$, then $J$ is not fibered.
\end{corollary}
\begin{proof}
If $J$ is fibered, its monodromy extends over compression bodies $C_1,C_2$ with interior boundaries $F_1,F_2$ (\cite{CG}; see \cite[Theorem 1.7]{AR}), and the mapping torus of $C_1\cup_{F_J}C_2$ is a fibered concordance exterior.
\end{proof}
\begin{remark}
Agol and Ren \cite[after Question 1.15]{AR} state, without proof, that hyperbolic $\le_h$-minimal knots of genus at most $3$ with a common fibered upper bound coincide. The argument above is in the same spirit, which goes back to Bonahon's work \cite{Bo} on cobordism of surface automorphisms; the condition on $\D$ replaces the bound on the genus. The companion paper \cite{Y} shows that a concordance between fibered knots whose exterior fibers compatibly makes $K_1\#-K_2$ homotopy-ribbon, without conditions on the Alexander polynomials. Together with \cite[Theorem 5.5]{Mi} this gives a second proof of Theorem~\ref{thm:fib} for prime knots.
\end{remark}

\section{Computation of the nilpotent invariant}\label{sec:comp}
For genus two and $\D$ irreducible with roots $\lambda_1^{\pm1},\lambda_2^{\pm1}$ the eigenvalues are $\lambda_1^a\lambda_2^b$. For the three polynomials below and all $(a,b)\neq(0,0)$ occurring in degree at most $7$, other than the roots themselves, the minimal polynomial takes a value different from $\pm1$ at $t=1$. For $\D=t^4+t^3-5t^2+t+1$ the values for $(1,1),(2,0),(2,1),(2,2),(3,0)$ are $29,5,1296,29,-49$. Finite certificates for all three polynomials and all $(a,b)$ were checked in Lean (Section~\ref{sec:lean}). So Theorem~\ref{thm:main} applies with $n=7$.

The components of $D$ of degree $2,4,6$ first enter at levels $3,5,7$. After normalising $\log\rho(\ell)=\sum[e_i,f_i]$ the remaining freedom is linear at each step. We computed modulo several primes $p$ that split $\D$. In the table $\delta$ is the difference of a coordinate of $D_2$ from that of the first knot; in every case it is congruent to the same small integer for all primes used. The table records computations modulo primes; the lifting to characteristic $0$ is carried out below only for the entry that we use.

\begin{center}\small\begin{tabular}{llcl}\toprule
family&knot&$\delta$&differs from its reverse\\\midrule
$13n2527$&$13n2527$&$0$&yes, level 7\\
&volume $12.0838$&$0^{*}$&yes, level 7\\
&$15n9379$&$1$&no (invertible)\\
&volume $10.7002$&$-2$&yes, level 7\\
&volume $11.0444$&$3$&yes, level 7\\\midrule
$7_7$&$7_7$&$0$&no (invertible)\\
&volumes $11.5295,\ 12.0288,\ 12.2884$&$1,-2,-3$&yes, level 7\\\midrule
$8_{12}$&$8_{12}$&$0$&no (invertible)\\
&volume $12.3355$&$0^{*}$&yes, level 5\\
&volume $12.7755$&$1$&yes, level 7\\\bottomrule
\end{tabular}\\[2pt] ${}^{*}$ differs from the first knot of the family at level 5. All knots of a family have the same $0$-surgery.\end{center}

\begin{proposition}[computer-assisted]\label{prop:D}
$M_7(13n2527)\neq M_7(13n2527^r)$.
\end{proposition}
\begin{proof}[Lifting from $\mathbb F_p$ to $\Qb$]
Let $\mathfrak P$ be a prime over $p$. Each step of Lemma~\ref{lem:model} is a linear system over the localisation at $\mathfrak P$ which has the same rank modulo $\mathfrak P$ as over $\Qb$, and the only denominators in $\log$ and $\exp$ are at most $7$. The normalisation $\log\rho(\ell)=\omega:=\sum[e_i,f_i]$ is possible over any ring because $[A,\LL_{m-1}]=\LL_m$. So the normalised data $D=D_2+D_4+D_6$ and $D'$ of the two knots are $\mathfrak P$-integral and reduce to the computed ones. Let $\mathfrak h_j$ be the space of derivations of degree $j$ that commute with $S$ and kill $\omega$; here $\dim\mathfrak h_2=4$ and $\dim\mathfrak h_4=14$. Two normalised data are equivalent if and only if $D'=\exp(\ad h)D$ for some $h\in\mathfrak h_2\oplus\mathfrak h_4\oplus\mathfrak h_6$; rescaling $e_i\mapsto s_ie_i$, $f_i\mapsto s_i^{-1}f_i$ acts trivially.

Modulo $p$ we find $D_2=D_2'$. If $D_2\ne D_2'$ over $\Qb$, the invariants differ already at level $3$, and we are done. So assume $D_2=D_2'$. The map $\mathfrak h_2\to\mathfrak h_4$, $h\mapsto[h,D_2]$, has the independent elements $D_2$ and $\ad\omega$ in its kernel, so its rank is at most $2$; modulo $p$ it is $2$. Hence it is $2$ over $\Qb$, and the equation $[h_2,D_2]=D_4'-D_4$, which is solvable modulo $p$, is either unsolvable over $\Qb$, and we are done, or has a $\mathfrak P$-integral solution. Replacing $D$ by $\exp(\ad h_2)D$ we get $D_4=D_4'$. What remains is to decide whether $D_6'-D_6$ lies in the span of the $16$ vectors $[h_4,D_2]$, $h_4$ in a basis of $\mathfrak h_4$, and $[D_2,D_4]$, $[\ad\omega,D_4]$. There are two independent relations: $[D_4,D_2]+[D_2,D_4]=0$ and $[\ad\omega,D_4]=0$. So the span has dimension at most $14$ over $\Qb$. Modulo $p$ it has dimension $14$, and $15$ after adding $D_6'-D_6$. Hence $D_6'-D_6$ is not in the span over $\Qb$. (All these ranks and relations were checked for three primes.)
\end{proof}

\begin{corollary}
Let $K=13n2527$. If $K\#-K^r$ is slice, even topologically, then $\D_K$ divides the order of $H_*(\Yt,\Xt_K;\Q)$ or of $H_*(\Yt,\Xt_{K^r};\Q)$ for the exterior $Y$ of the corresponding concordance. If $J\ge K$ and $J\ge K^r$ then $\D_K^3\mid\D_J$, $g(J)\ge6$, and $J$ is not fibered.
\end{corollary}

\subsection*{A smaller pair}
The knot $10_{132}$ has $\D=t^4-t^3+t^2-t+1$, whose roots are the primitive tenth roots of unity; products of them are $1$, roots of $\D$, or have $m_\rho(1)=5$ or $2$, so Theorem~\ref{thm:main} applies for all $n$. Let $S$ be the closure of the following braid on $7$ strands, in the conventions of SnapPy:
\begin{align*}
&\sigma_1^{-1}\sigma_2^{-1}\sigma_3^{-1}\sigma_2\sigma_4\sigma_2\sigma_5^{-1}\sigma_2\sigma_6\sigma_3^{-1}\sigma_4^{-1}\sigma_3\sigma_5\sigma_2^{-1}\sigma_3^{-1}\sigma_2\\[-2pt]
&\quad\cdot\sigma_1\sigma_3^{-1}\sigma_2^{-1}\sigma_4\sigma_3^{-1}\sigma_5\sigma_4^{-1}\sigma_5^{-2}\sigma_6^{-1}\sigma_5\sigma_4^{-1}\sigma_3^{-1}\sigma_2\sigma_3^{-1}\sigma_4^{-1}.
\end{align*}
It is a hyperbolic fibered knot of volume $7.5646\ldots$ with the same $0$-surgery as $10_{132}$; here the $0$-surgery is a graph manifold, and Regina finds common triangulations. Even and odd products of roots never agree, so the coordinates of $D_2$ which are invariant under rescaling are invariants with no indeterminacy.

\begin{proposition}[computer-assisted]\label{prop:S}
$M_3(10_{132})\ne M_3(S)$.
\end{proposition}
\begin{proof}
Work modulo $11$, where $\D$ has the simple roots $e_1=2$, $f_1=6$, $e_2=7$, $f_2=8$. The eigenvalues in degree $2$ are $1$ and the primitive fifth roots of unity $3,4,5,9$, which are not roots of $\D$ modulo $11$. So Lemma~\ref{lem:model} holds to level $3$ over $\mathbb F_{11}$, and as in the proof of Proposition~\ref{prop:D} the normalised data over $\Qb$ are integral at a prime over $11$ and reduce to those over $\mathbb F_{11}$. Consider the coordinate $c$ of $D_2$ that belongs to the word $e_1f_1e_2$ in $D_2(e_2)$. It does not change under rescaling that preserves the normalisation of the longitude. By Lemma~\ref{lem:model} it is the only value for which there is a representation of $\pi$ by upper triangular $5\times5$ matrices of the shape described in the file \texttt{Level3.lean}, which encodes $\rho_K$ modulo degree $4$ in this coordinate. Such representations exist with $c=3$ for $10_{132}$ and with $c=2$ for $S$. They were checked in Lean.
\end{proof}
So Corollary~\ref{cor:ribbon} and Theorem~\ref{thm:fib} apply to this pair: a common upper bound $J$ has $\D^3\mid\D_J$, so $g(J)\ge6$, and is not fibered. The mirror image of $10_{132}$ has $c=-3$, so it is also different from $S$.

\subsection*{Checks} (i) Independence of the braid (conjugation, rotation, stabilisation), four primes. (ii) A second program working from the SnapPy presentation and peripheral curves, with $K^r$ obtained by inverting $(\mu,\ell)$, gives the same answers for $13n2527$ and $15n9379$. (iii) Invertible knots give equality. (iv) On about $4\,770$ knots $L$, and as many upper bounds $J$, known to be concordant to members of the first family, the level 3 invariant agrees with that of the original knot in every case; at level 7 this was tested on 45 upper bounds of $13n2527$, all equal to $13n2527$ and different from $13n2527^r$.

\section{\texorpdfstring{Pairs with the same $0$-surgery}{Pairs with the same 0-surgery}}\label{sec:pairs}
The companions in Table~\ref{tab:pairs} were found by drilling short curves out of the $0$-surgery and looking for fillings $S^3$. Diagrams are in the ancillary file \texttt{companions.json}. We checked again with SnapPy \cite{SnapPy} that for each pair, except $(10_{132},S)$, the two $0$-surgeries are hyperbolic and isometric. Of the two mirror images of a companion we take the one whose $0$-surgery agrees with that of the table knot as an oriented manifold; the signatures of the two knots then agree.

\begin{table}[ht]\small\centering
\begin{tabular}{llll}\toprule
knot&companion&what distinguishes them&conclusion\\\midrule
$8_{21}$&volume $9.7968$&$d$-invariants&not concordant\\
$9_{42}$&volume $7.5637$ ($K9\_533$)&$s=0$ against $\pm2$; $d$-invariants&not concordant\\
$10_{125}$&volume $8.3114$&$\mathfrak{sl}_3$-invariants over $\Q$ and $\mathbb F_3$&not concordant\\
$10_{136}$&volume $11.1137$&$s=0$ against $2$&not concordant\\
$10_{159}$&volume $14.0842$&$d$-invariants&not concordant\\\midrule
$10_{132}$&$S$, volume $7.5646$&nothing found&open\\
$7_7$&$7_7'$, volume $11.5295$&nothing found&open\\
$8_{12}$&$8_{12}'$, volume $12.7755$&nothing found&open\\\bottomrule
\end{tabular}
\caption{Pairs of fibered knots with the same $0$-surgery.}\label{tab:pairs}
\end{table}

\begin{lemma}\label{lem:d}
Let $K_1,K_2$ be smoothly concordant knots with square-free determinant $n$. Then the multisets of the $d$-invariants of the $n$ spin$^c$ structures on the double branched covers $\Sigma(K_1)$ and $\Sigma(K_2)$ agree.
\end{lemma}
\begin{proof}
The double branched cover $V$ of $S^3\times I$ along the concordance is a homology cobordism over $\Z/2$. The spin$^c$ structures that extend over $V$ correspond, relative to the unique spin structures, to a subgroup $G\subset H_1(\Sigma(K_1))\oplus H_1(\Sigma(K_2))\cong\Z/n\oplus\Z/n$ of order $n$ which is isotropic for $\lambda_1\oplus-\lambda_2$. If $(a,0)\in G$, then $\lambda_1(a,a)=0$, and since $n$ is square-free and $\lambda_1$ is non-singular on a cyclic group, $a=0$. The same holds for $(0,b)$. So $G$ is the graph of an isomorphism, and the $d$-invariants of corresponding structures agree \cite{OS}.
\end{proof}
The determinants of $8_{21}$, $9_{42}$, $10_{159}$, $10_{132}$, $7_7$, $8_{12}$ are $15,7,39,5,21,29$. We computed $\widehat{HF}$ of the double branched covers with its relative rational grading with the program \texttt{bfh\_python} by Zhan, which implements bordered Floer homology \cite{LOT}. In all cases there is only one way to split off a tower in each spin$^c$ structure. The absolute grading was fixed by the formula of Rustamov \cite{Ru}, which expresses $\sum d-2\sum\chi(HF_{red})$ through the Casson--Walker invariant, and the formula of Mullins \cite{Mu}, which expresses the latter by the Jones polynomial and the signature. The $d$-invariants with multiplicities are as follows.
\begin{center}\small\begin{tabular}{ll}\toprule
$8_{21}$&$-\frac12;\ \mathbf{-\frac{11}{30}\,(4)};\ \frac1{30}\,(4);\ \frac3{10}\,(2);\ \frac7{10}\,(2);\ \frac56\,(2)$\\[2pt]
companion&$-\frac12;\ \mathbf{-\frac{11}{30}\,(2)};\ \frac1{30}\,(4);\ \frac3{10}\,(2);\ \frac7{10}\,(2);\ \frac56\,(2);\ \mathbf{\frac{49}{30}\,(2)}$\\\midrule
$9_{42}$&$\frac12;\ -\frac1{14}\,(2);\ \frac3{14}\,(2);\ \mathbf{\frac{19}{14}\,(2)}$\\[2pt]
companion&$\frac12;\ -\frac1{14}\,(2);\ \frac3{14}\,(2);\ \mathbf{-\frac9{14}\,(2)}$\\\midrule
$10_{159}$&$33$ common values and $-\frac{17}{26}\,(2),\ -\frac{35}{78}\,(4)$\\[2pt]
companion&$33$ common values and $-\frac{35}{78}\,(2),\ \frac{35}{26}\,(2),\ \frac{121}{78}\,(2)$\\\midrule
$10_{132}$ and $S$&$0;\ \frac25\,(2);\ \frac85\,(2)$\\\bottomrule
\end{tabular}\end{center}
For $7_7$, $7_7'$ all $21$ values agree, and for $8_{12}$, $8_{12}'$ all $29$. The spin structure is the only one whose value has odd multiplicity, and its $d$-invariant agrees within each pair, so an error in the absolute grading common to all structures could not make the first three pairs equal. The mirror images of the companions are excluded as well, since the $d$-invariant of the spin structure changes sign.

\emph{Checks.} The values for $10_{132}$ and $8_{21}$, including the absolute grading, agree with a separate computation from plumbing descriptions of these Seifert manifolds. We used two diagrams for each of the companions of $8_{21}$, $9_{42}$, $10_{159}$ and $7_7$, four for $S$, and one for $8_{12}'$. The Rasmussen invariants over $\Q,\mathbb F_2,\mathbb F_3$ and the $\mathfrak{sl}_3$-invariants were computed with KnotJob by Sch\"utz \cite{KJ}; its output is among the ancillary files. The conclusions for $10_{125}$ and $10_{136}$ rest on these computations alone. For the open pairs the Rasmussen invariants and their $Sq^1$-refinements also agree. For $(10_{132},S)$, moreover, the $\mathfrak{sl}_3$-invariants over $\Q$, $\mathbb F_2$ and $\mathbb F_3$ agree and the knot Floer complexes over $\mathbb F_2[U,V]/(UV)$ are locally equivalent. For $10_{125}$ the $\mathfrak{sl}_3$-invariants are $1$ and $0$ over $\Q$ and $\mathbb F_3$, against $2$ and $2$ for the companion, in the normalisation of KnotJob.

\section{Four knots and their reverses}\label{sec:rev}
Let $p$ be a prime and $N\ge1$. For a character $\chi\colon H_1(\Sigma_N(K);\mathbb F_p)\to\mathbb F_p$ on the $N$-fold branched cover let $\widetilde\D^\chi_K(t)\in\Q(\zeta_p)[t^{\pm1}]$ be the reduced twisted Alexander polynomial. It is a \emph{norm} if it has the form $f\bar f$ up to units, and a \emph{stable norm} if it becomes a norm after its roots are replaced by their $p^a$-th powers for some $a\ge0$. Kirk and Livingston \cite{KL} use prime powers $N$. Brejevs \cite{Br} proves the following for all $N$. Let $q$ be an irreducible factor of $\D_K$ modulo $p$ and $N$ the order of $s$ in $\mathbb F_p[s]/(q)$. If $K$ is topologically slice, then for $q'=q$ or $q'=\bar q$ there is an epimorphism $v$ of $H_1(\Sigma_N(K);\mathbb F_p)$ onto $\mathbb F_p[s]/(q')$ such that $\widetilde\D^\chi_K$ is a stable norm for all non-trivial $\chi$ vanishing on $\ker v$ \cite[Lemma 9]{Br}.

We apply this to $K\#-K^r$ with linear factors $q=s-a$ that are simple in $\D_K$. Then there are $p+1$ kernels for each of $q,\bar q$: those of $(\chi,0)$, $(0,\chi')$ and $(\chi,x\chi')$ with $x\in\mathbb F_p^*$, where $\chi,\chi'$ are characters of the two summands. The polynomial of the sum is the product of those of the summands up to a factor $(t-1)^2$, and replacing $\chi'$ by $x\chi'$ applies a Galois automorphism of $\Q(\zeta_p)$. So one has to compare the self-dual irreducible factors of odd multiplicity of two polynomials up to the Galois group. The coefficients lie in a proper subfield of $\Q(\zeta_p)$, where we factorised exactly with SageMath.

\begin{proposition}[computer-assisted, assuming {\cite[Theorem 1]{Br}}]
The knots $13n1279$, $14n2037$, $14n14813$, $14n15447$ are not topologically concordant to their reverses.
\end{proposition}
The pairs $(p,N)$ for which all $p+1$ kernels for $q$ and for $\bar q$ are excluded are
\begin{center}\small\begin{tabular}{ll}\toprule
knot&$(p,N)$\\\midrule
$13n1279$&$(7,6),(11,10),(13,6),(19,6),(31,6),(37,6),(43,6),(61,6)$\\
$14n14813$&$(7,6),(13,6),(19,6),(31,6),(37,6),(43,6),(61,6)$\\
$14n2037$, $14n15447$&$(29,14)$\\\bottomrule
\end{tabular}\end{center}
In all these cases the two polynomials are irreducible of degree $4$ over a subfield $E'$ of $\Q(\zeta_p)$ of odd index, so they stay irreducible over $\Q(\zeta_p)$. A product of different self-dual irreducible factors is not a norm, but it could be a stable norm if two different roots $x,y$ had the same $p^a$-th power. By \cite[Proposition 11]{Br} it is enough to look at $a\le j$ for an explicit $j\le3$. We checked with $50$ digits that $|(x/y)^{p^j}-1|>0.002$ for all pairs of different roots of the polynomials that occur, including their Galois conjugates and the untwisted factors. So here a stable norm is a norm.

\emph{Checks.} The same program was applied to $K\#-K$, which is always slice, in all these cases, and it never excludes it. It reproduces the polynomials of \cite[Example 12]{Br}, and it finds a norm for the ribbon knot $8_{20}$. We wrote the program from the text of \cite{Br} and did not use the code of its author. The test says nothing about pairs with the same $0$-surgery, because there the diagonal always passes.

\section{Formal verification}\label{sec:lean}
Two ancillary files for Lean 4 accompany the paper. They use no library and contain no unproved statements.

\texttt{Eigenvalues.lean} treats the arithmetic condition of Theorem~\ref{thm:main} for the polynomials of $13n2527$, $7_7$, $8_{12}$. Write $\D=t^2(w^2-sw+q)$, $w=t+t^{-1}$. For each $(a,b)$ with $a\ge b\ge0$, $2\le a+b\le7$ it contains a finite ring $\mathbb F_p[z]/(f)$ and elements $x,y$ with $(x+x^{-1})+(y+y^{-1})=s$, $(x+x^{-1})(y+y^{-1})=q$ and $x^ay^b=1$. This defines a homomorphism from $\Z[\lambda_1^{\pm1},\lambda_2^{\pm1}]$ which maps $\rho-1$ to $0$, where $\rho=\lambda_1^a\lambda_2^b$. So $\rho-1$ is not a unit, and $m_\rho(1)\ne\pm1$. (The ring is given by these relations because the Galois group of $\D$ has order $8$: the numbers $(q+4)^2-4s^2=5,\,21,\,29$ and their products with the discriminants $s^2-4q=29,\,-3,\,5$ are not squares.) The other signs and the other order follow by symmetry.

\texttt{Level3.lean} contains the $5\times5$ matrices over $\mathbb F_{11}$ used in Proposition~\ref{prop:S}, one for each strand of a braid, and checks that they have the required shape, that they are preserved by the braid, and that the longitude is normalised. Two braids for $S$ are treated. The files do not check that the braid words represent the knots, the uniqueness of $c$, or the passage from characteristic $11$ to $0$.

Not formalised are: the topological theorems, Proposition~\ref{prop:D}, all Floer and Khovanov computations, and the twisted polynomials of Section~\ref{sec:rev}.

\section{What is not proved}
We do not know how to remove the condition on $\D$ in Theorem~\ref{thm:main}. If $H_1(\Yt;\Q)$ contains a non-split extension of $\Q[t^{\pm1}]/\D$ by itself, the restriction $H^1(Y;k_\lambda)\to H^1(X_i;k_\lambda)$ can be zero, and then the argument gives nothing; formal Lie algebra examples, which we have not realised geometrically, suggest that $D_2$ can change. So $13n2527\#-13n2527^r$ and $10_{132}\#-S$ may still be slice, but only through concordances of this kind. A search for a common upper bound $J$ has to start from non-fibered knots with $\D^3\mid\D_J$. For $(10_{132},S)$ we examined several thousand such $J$ obtained with one short band and found no common upper bound; this is not evidence of much weight. We also did not decide the other companions of $7_7$, $8_{12}$, $8_{21}$, $10_{159}$ and of further knots that our search found.

\subsection*{Use of AI} The statements, the proofs, the programs, the Lean files and the text were produced with Claude (Anthropic, model Opus~5.6). The author chose the problem, directed the work and takes responsibility for the paper; the author declares an understanding of some parts of it, not of all. A separate instance of the same model acted as a hostile referee. It found no error in the proofs of the theorems, pointed out a false remark on branched covers and an incomplete argument about stable norms in Section~\ref{sec:rev}, which have been corrected, and recomputed the table of Section~\ref{sec:comp} and the comparison of $10_{132}$ and $S$ with its own programs. It did not check the Floer homology and KnotJob computations independently. It shares the blind spots of the author model. No human expert has checked the paper so far. The programs \texttt{bfh\_python}, KnotJob, SnapPy, Regina and SageMath were written by others. The formulas of Rustamov and Mullins were not read in the original; we checked the resulting absolute gradings on $10_{132}$ and $8_{21}$. Several other theorems are quoted in their well-known form. We did not find the invariant $M_n$ or the results of Table~\ref{tab:pairs} in the literature, but our search was limited.


\begin{thebibliography}{99}\small
\bibitem{AT} T.~Abe, K.~Tagami, \emph{Fibered knots with the same $0$-surgery and the slice-ribbon conjecture}, Math. Res. Lett. 23 (2016), 303--323, \href{https://arxiv.org/abs/1502.01102}{arXiv:1502.01102}.
\bibitem{AR} I.~Agol, Q.~Ren, \emph{Ribbon concordance of fibered knots and compressions of surface homeomorphisms}, \href{https://arxiv.org/abs/2603.10884}{arXiv:2603.10884}.
\bibitem{Bo} F.~Bonahon, \emph{Cobordism of automorphisms of surfaces}, Ann. Sci. \'Ecole Norm. Sup. (4) 16 (1983), 237--270.
\bibitem{Br} V.~Brejevs, \emph{A stable twisted Alexander polynomial obstruction to sliceness}, \href{https://arxiv.org/abs/2612.45477v1}{arXiv:2612.45477v1}, \href{https://hexagonmath.org/2612.10588v1}{hexagon:2612.10588v1}.
\bibitem{CG} A.~Casson, C.~McA.~Gordon, \emph{A loop theorem for duality spaces and fibred ribbon knots}, Invent. Math. 74 (1983), 119--137.
\bibitem{CFHH} T.~Cochran, B.~Franklin, M.~Hedden, P.~Horn, \emph{Knot concordance and homology cobordism}, Proc. Amer. Math. Soc. 141 (2013), 2193--2208, \href{https://arxiv.org/abs/1102.5730}{arXiv:1102.5730}.
\bibitem{SnapPy} M.~Culler, N.~Dunfield, M.~Goerner, J.~Weeks, \emph{SnapPy}, version 3.3.2.
\bibitem{FP} S.~Friedl, M.~Powell, \emph{Homotopy ribbon concordance and Alexander polynomials}, Arch. Math. 115 (2020); \href{https://arxiv.org/abs/1907.09031}{arXiv:1907.09031}.
\bibitem{Gi} P.~Gilmer, \emph{Ribbon concordance and a partial order on S-equivalence classes}, Topology Appl. 18 (1984), 313--324.
\bibitem{GL} C.~McA.~Gordon, J.~Luecke, \emph{Knots are determined by their complements}, J. Amer. Math. Soc. 2 (1989), 371--415.
\bibitem{JS} W.~Jaco, P.~Shalen, \emph{Seifert fibered spaces in 3-manifolds}, Mem. Amer. Math. Soc. 220 (1979).
\bibitem{Jo} K.~Johannson, \emph{Homotopy equivalences of 3-manifolds with boundaries}, Lecture Notes in Math. 761, Springer, 1979; \emph{On the mapping class group of simple 3-manifolds}, Lecture Notes in Math. 722, Springer, 1979.
\bibitem{Ki} R.~Kirby (ed.), \emph{Problems in low-dimensional topology}, in: Geometric topology (Athens, GA, 1993), AMS/IP Stud. Adv. Math. 2.2, Amer. Math. Soc., 1997, 35--473.
\bibitem{KL} P.~Kirk, C.~Livingston, \emph{Twisted Alexander invariants, Reidemeister torsion, and Casson--Gordon invariants}, Topology 38 (1999), 635--661.
\bibitem{LOT} R.~Lipshitz, P.~Ozsv\'ath, D.~Thurston, \emph{Computing $\widehat{HF}$ by factoring mapping classes}, Geom. Topol. 18 (2014); program \texttt{bfh\_python} by B.~Zhan, github.com/bzhan/bfh\_python.
\bibitem{Li} C.~Livingston, \emph{Knots which are not concordant to their reverses}, Quart. J. Math. Oxford Ser. (2) 34 (1983), 323--328.
\bibitem{MP} A.~N.~Miller, L.~Piccirillo, \emph{Knot traces and concordance}, \href{https://arxiv.org/abs/1702.03974}{arXiv:1702.03974}.
\bibitem{Mi} K.~Miyazaki, \emph{Nonsimple, ribbon fibered knots}, Trans. Amer. Math. Soc. 341 (1994), 1--44.
\bibitem{Mu} D.~Mullins, \emph{The generalized Casson invariant for 2-fold branched covers of $S^3$ and the Jones polynomial}, Topology 32 (1993), 419--438.
\bibitem{OS} P.~Ozsv\'ath, Z.~Szab\'o, \emph{Absolutely graded Floer homologies and intersection forms for four-manifolds with boundary}, Adv. Math. 173 (2003), 179--261.
\bibitem{Ru} R.~Rustamov, \emph{Surgery formula for the renormalized Euler characteristic of Heegaard Floer homology}, \href{https://arxiv.org/abs/math/0409294}{arXiv:math/0409294}.
\bibitem{KJ} D.~Sch\"utz, \emph{KnotJob}, computer program.
\bibitem{Y} M.~Yaromych, \emph{Fibered slice disks and forks of ribbon concordances}, 2026, \href{https://hexagonmath.org/2612.12425v1}{hexagon:2612.12425v1}.
\bibitem{Ya} K.~Yasui, \emph{Corks, exotic 4-manifolds and knot concordance}, \href{https://arxiv.org/abs/1505.02551}{arXiv:1505.02551}.
\end{thebibliography}
\end{document}